\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[hidelinks,bookmarksopen=true,bookmarksnumbered=true,pdfpagemode=UseOutlines]{hyperref}
\hypersetup{pdfauthor={EntropyOutOfEntropy},pdftitle={Regularity and Induced Stars in Kotzig's Generalized Friendship Graphs}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\cF}{\mathcal F}
\newcommand{\bd}{\partial}
\newcommand{\PK}{P(k)}
\newcommand{\K}{K_{1,4}}
\title[Regularity and induced stars in $P(k)$-graphs]{Regularity and induced stars in Kotzig's\\generalized friendship graphs}
\DeclareRobustCommand{\penname}{\textnormal{EntropyOutOfEntropy}\\[3pt]\textnormal{\small\href{mailto:maradona20200204@gmail.com}{maradona20200204@gmail.com}}}
\author[EntropyOutOfEntropy]{\penname}
\date{}
\begin{document}
\begin{abstract}
Suppose that every two distinct vertices of a finite simple graph of order at least two are joined by exactly one simple path of length $k$, where $k\ge3$. We prove that the graph cannot be $4$-regular and that it must contain an induced $K_{1,4}$. Both arguments count triangles relative to the partition of the edges into $(k+1)$-cycles. In the regular case, counting the edges leaving $k$-cycles reduces the proof to two possible numbers of $(k+2)$-cycles. For the induced star, a parity theorem of Thomason rules out common vertex blocks on distinct $(k+1)$-cycles and bounds the number of triangles missed by the first count. Consequently, a graph of maximum degree four satisfying the path condition must have both a vertex of degree two and a vertex of degree four on no triangle.
\end{abstract}
\maketitle

\section{Introduction}
A $\PK$-graph is a finite simple undirected graph with at least two vertices in which each pair of distinct vertices is joined by exactly one simple path of length $k$. Length counts edges. The path need not be shortest. For $k=2$ the condition says that each pair has exactly one common neighbour. Kotzig's conjecture asserts that there are no $\PK$-graphs for $k\ge3$. Bondy \cite{Bondy} surveys the problem and its early history.

We prove the conjecture under either of two restrictions. The first concerns the degrees of all vertices. The second concerns the structure of a single neighbourhood.
\pdfbookmark[2]{Theorem A: No 4-regular P(k)-graphs}{mainreg}
\begin{theorem}\label{reg}
For every $k\ge3$ there is no $4$-regular $\PK$-graph.
\end{theorem}
\pdfbookmark[2]{Theorem B: An induced K1,4}{mainstar}
\begin{theorem}\label{star}
Every $\PK$-graph with $k\ge3$ contains an induced $\K$. Equivalently, some vertex has four pairwise nonadjacent neighbours.
\end{theorem}

The two statements impose different restrictions even at maximum degree four. A vertex of degree four can be the centre of an induced $\K$ precisely when it lies on no triangle. A $4$-regular graph may have many such vertices. Theorem~\ref{reg} excludes all $4$-regular $\PK$-graphs, while Theorem~\ref{star} also applies when the degrees vary.

The common starting point is a local count. The path condition partitions the edges into cycles of length $k+1$. A triangle can shorten an arc of such a cycle by one edge or lengthen it by one edge. Two such changes often give competing paths with the same ends. Section~\ref{records} makes this restriction precise. In the regular case every triangle enters the count, which gives a density bound after deleting a cycle. In the absence of an induced star, some triangles can escape the count. We control them by studying the paths they induce in each colour class.

\section{Basic cycles and triangle records}\label{records}
Fix a $\PK$-graph $G$ with $k\ge3$. Put $N=k+1$, write $n=|V(G)|$, and let $\cF$ be the set of its $N$-cycles, called \emph{basic cycles}. Set $m=|\cF|$. Cycles are counted without orientation or choice of starting point.

For an edge $xy$, the unique $k$-path between $x$ and $y$ avoids $xy$ and closes with it to a basic cycle. Deleting $xy$ reverses this construction. Thus each edge belongs to exactly one basic cycle. Colour each edge by this cycle and write
\[
 S(v)=\{A\in\cF:v\in V(A)\}.
\]
Then $d(v)=2|S(v)|$ and $|E(G)|=mN$. In particular, all degrees are positive and even. We will repeatedly use the following consequence. Replacing part of a basic cycle to obtain a different $N$-cycle retaining even one of its edges is impossible.

We use the following known facts. Kostochka \cite[p.~341, properties (ii), (iii), (v), (vi), (viii)]{Kost} gives $k\ge21$, $m\ge3$, and, with $t$ the number of $(N+1)$-cycles,
\begin{equation}\label{cong}
 mN\equiv (N+1)t\pmod 4.
\end{equation}
Distinct basic cycles have different vertex sets and meet in at least three vertices. Winter's Corollary~3.16 \cite{Winter} excludes intersection sizes three and four. Thus
\begin{equation}\label{inter}
 5\le |V(A)\cap V(B)|<N\qquad(A,B\in\cF,\ A\ne B).
\end{equation}
We also use Winter's Lemma~2.7(ii) and Observation~2.10(2). There is no $4$-cycle, and every cycle of length at least $k-1$ meets every even cycle in at least two vertices. In particular, no edge lies on two triangles, and deleting all vertices of a $k$-cycle or a basic cycle leaves a graph with no even cycle.

Call $x\in V(A)$ an \emph{exit} of $A$ if it has a neighbour outside $V(A)$. Each $B\ne A$ contains two distinct exits of $A$. Indeed a maximal run of vertices of $B$ outside $A$ has two distinct neighbours along $B$ in $A$, by \eqref{inter}.

We record a triangle on $A$ in either of two ways.
\begin{itemize}
\item A \emph{short chord} joins $x$ and $y$ where $x,p,y$ are consecutive on $A$. We call $p$ its centre.
\item An \emph{external triangle} consists of an edge $xy$ of $A$ and a common neighbour of $x,y$ outside $V(A)$.
\end{itemize}
A record specifies both the triangle and the basic cycle. A triangle can have several records.

\begin{lemma}\label{local}
A basic cycle with an external triangle has exactly one record. Any basic cycle has at most two short chords. If it has two, their centres are exactly its exits and belong to every basic cycle.
\end{lemma}
\begin{proof}
Two external triangles would use distinct cycle edges. Delete two adjacent edges of $A$ avoiding both specified edges, possible since $N\ge22$. The remaining arc has length $N-2$. Replacing either specified edge by its external detour gives two different $k$-paths with the same ends.

If a short chord and an external triangle coexist, the edge used by the latter cannot be either edge bypassed by the chord, since an edge belongs to at most one triangle. Make both changes at once. The resulting simple cycle loses one vertex, gains one new vertex, and retains an edge of $A$, contradicting uniqueness.

Two short-chord centres cannot be adjacent, since their triangles would share an edge. They cannot be at distance two along $A$ either. Label the vertices cyclically as $v_0,\ldots,v_{N-1}$ with centres $v_1,v_3$. The chords $v_0v_2,v_2v_4$ give distinct spanning paths on these vertices with the same ends,
\[
\begin{aligned}
 &v_1,v_2,v_0,v_{N-1},v_{N-2},\ldots,v_4,v_3,\\
 &v_1,v_0,v_{N-1},v_{N-2},\ldots,v_4,v_2,v_3.
\end{aligned}
\]
Both have length $k$.

Now let $p,q$ be two centres. If an exit $x$ differs from both, it has a cycle neighbour $y$ different from both, by the distance-two exclusion. Take $z$ outside $A$ adjacent to $x$. Prepend $zx$ to the $x$--$y$ path $A-xy$. The resulting path has length $N$ and contains both centres internally. Bypassing just $p$ or just $q$ yields two distinct $k$-paths from $z$ to $y$. Hence the exits lie in $\{p,q\}$. Every other basic cycle contains at least two exits, so it contains both. Applying the same argument to a different pair of centres excludes a third centre.
\end{proof}

Let $T$ count distinct recorded triangles, $R$ count records, and $h$ count basic cycles with two short chords. Then
\begin{equation}\label{budget}
 T\le R\le m+h.
\end{equation}
If a triangle has two edges of one colour, it has a short-chord record. Otherwise its three edges have distinct colours. For such a triangle to go unrecorded, each vertex must also lie on the basic cycle colouring the opposite edge. Thus every vertex of an unrecorded triangle has degree at least six.

\section{The regular case}\label{regular}
Throughout this section assume that $G$ is $4$-regular. Each vertex belongs to exactly two basic cycles, so
\begin{equation}\label{size}
 mN=2n.
\end{equation}
No vertex belongs to all $m\ge3$ basic cycles. Lemma~\ref{local} gives $h=0$, and every triangle is recorded. Hence $G$ has at most $m$ triangles.

\subsection{Reduction to three basic cycles}
\begin{lemma}\label{parity}
In any finite simple graph with all degrees even, the number of simple paths of length $j$ starting at a fixed vertex is even for every $j\ge1$.
\end{lemma}
\begin{proof}
The assertion holds for $j=1$. Extend each simple path of length $j-1\ge1$ by one edge, forbidding only immediate reversal. The number of choices for each path is odd. An extension that fails to be simple ends in a cycle of length at least three, meeting the preceding path only at the vertex where that cycle begins. Reverse the final cycle while retaining the initial path. This is a fixed-point-free involution on the failed extensions. Thus the count has the same parity at lengths $j-1$ and $j$.
\end{proof}
For $j=k$ the count is $n-1$. Hence $n$ is odd and
\begin{equation}\label{mod}
 mN\equiv (N+1)t\equiv2\pmod4.
\end{equation}
In particular $m\ne4$.

\par\penalty-500\vspace{0pt}
\begin{lemma}\label{three}
We have $m=3$, $n=3N/2$ and $N\equiv2\pmod4$.
\end{lemma}
\begin{proof}
Delete the vertices of a basic cycle $A$. Write $H=G-V(A)$ and $s=|V(H)|=(m/2-1)N$. At most $2N$ edges leave $A$, so
\[
 |E(H)|\ge2s-N=(m-3)N.
\]
The graph $H$ has no even cycle. Two distinct cycles meeting in at least two vertices would contain three internally disjoint paths with the same ends. Indeed, take an excursion of one cycle off the other, possibly a single chord, together with the two complementary arcs. Two paths have the same parity, giving an even cycle. Thus the cycles of $H$ meet pairwise in at most one vertex.

Let $H$ have $d$ components, $u$ triangles and $w$ longer cycles. Deleting one edge from each cycle gives a spanning forest, since the cycles are edge-disjoint. Each triangle leaves two forest edges and each longer cycle leaves at least four. Thus
\[
 |E(H)|=s-d+u+w,\qquad 2u+4w\le s-d.
\]
Since $u\le m$ and $d\ge1$, it follows that
\[
 (m-3)N\le \tfrac54(s-1)+\tfrac m2,
 \qquad (3m-14)N\le4m-10.
\]
For $m\ge5$ the last inequality fails already at $N=22$. Now use $m\ge3$, \eqref{size} and \eqref{mod}.
\end{proof}

\subsection{Edges leaving a cycle}
Write $\bd C$ for the edges with precisely one endpoint in $V(C)$.

\begin{lemma}\label{boundary}
Every $k$-cycle $C$ satisfies $|\bd C|\ge N+2$.
\end{lemma}
\begin{proof}
Here $H=G-V(C)$ has $s=(k+3)/2<k$ vertices and no even cycle. We show that no component contains two cycles.

Suppose to the contrary that a component contains at least two cycles. As in Lemma~\ref{three}, its blocks are bridges and odd cycles. In its block-cut tree take the minimal subtree spanning all cycle blocks. A leaf of this subtree is a cycle $A$ with a single cut vertex $u$ through which all routes to other cycles pass. Take a nearest other cycle $B$ and a shortest path $P$ from $A$ to $B$, with ends $u,v$. If the cycles meet, take $u=v$ and $P$ trivial.

Write $|A|=2a+1$, $|B|=2b+1$. Choose $x\in A$ with arc lengths $a,a+1$ to $u$, and $y\in B$ with arc lengths $b,b+1$ to $v$. Pair the short arc in either cycle with the long arc in the other. Together with $P$ these give two distinct $x$--$y$ paths of length $a+|E(P)|+b+1$.

Since $x\ne u$, any branch of $H$ attached at $x$ off $A$ is a tree. If $x$ has a neighbour in $C$, use that edge. Otherwise $4$-regularity supplies such a tree branch, and a leaf away from $x$ has a neighbour in $C$. In either case we obtain a path from $x$ to some $z\in C$ meeting the two constructed paths only at $x$ and meeting $C$ only at $z$. The resulting two $z$--$y$ paths have common length $L\le s$, since all their vertices except $z$ lie in $H$. Extend both from $z$ along the same $k-L$ edges of $C$. This gives distinct simple $k$-paths with the same ends, a contradiction.

Consequently $|E(H)|\le s$, and $|\bd C|=4s-2|E(H)|\ge2s=N+2$.
\end{proof}

\subsection{A graph on the four neighbours}
For each $v$ define $H_v$ on $N_G(v)$ by joining $x$ and $y$ if $xvy$ is an arc of a $(k+2)$-cycle. At most one such cycle uses that arc, since the complementary path has length $k$. Let $q(v)$ and $r(e)$ count $(k+2)$-cycles containing $v$ and $e$, respectively. Thus
\[
 |E(H_v)|=q(v),\qquad d_{H_v}(x)=r(vx).
\]
For a $k$-cycle $C$ through $v$ let $b_C(v)=|N_G(v)\setminus V(C)|$.

\begin{lemma}\label{pairs}
The edges of $\overline H_v$ partition into copies of $K_{2,2}$ and $K_{1,2}$. Each $K_{1,2}$ in this partition comes from a distinct $k$-cycle $C$ through $v$ with $b_C(v)=1$. In particular,
\begin{equation}\label{cost}
 \sum_{\substack{C\ni v\\ |C|=k}}b_C(v)\le (6-q(v))/2.
\end{equation}
\end{lemma}
\begin{proof}
A pair $xy$ belongs to $\overline H_v$ exactly when the unique $k$-path from $x$ to $y$ passes through $v$. Split this path at $v$.

If both pieces have length at least two, close them by $vx$ and $vy$. We obtain two cycles meeting only at $v$, with lengths summing to $k+2$. Choose a cycle neighbour of $v$ on each cycle and take the longer arc from each chosen neighbour to $v$. Their union is a $k$-path. The four choices give a $K_{2,2}$.

If one piece is just $xv$, closing the other by $vy$ gives a $k$-cycle $C$ with $x$ outside it. Each neighbour outside $C$ pairs with both cycle neighbours. Group all pairs obtained from $C$ together. They form a $K_{2,2}$ when $b_C(v)=2$ and a $K_{1,2}$ when $b_C(v)=1$. In the latter case the fourth neighbour lies on $C$ and its edge to $v$ is a chord.

For any pair in any group, the unique path recovers the cycle pair or the single cycle by the same splitting rule. Hence two groups sharing a pair coincide. Each outside neighbour counted in \eqref{cost} accounts for two distinct pairs, which proves the bound.
\end{proof}

In particular $q(v)$ is even. If $q(v)=4$, the two edges of the complement must be adjacent. For $q(v)=2$, the two edges of $H_v$ are adjacent or disjoint. This gives the complete list below, with the four multiplicities in increasing order.
\[
\begin{array}{c|c|c|c}
\text{Type}& (r(vx):x\in N_G(v))&q(v)&\text{Bound in \eqref{cost}}\\ \hline
 A&(0,0,0,0)&0&3\\
 B&(0,1,1,2)&2&2\\
 C&(1,1,1,1)&2&2\\
 D&(1,2,2,3)&4&1\\
 E&(3,3,3,3)&6&0
\end{array}
\]
Three details will be useful. At type A, removing a $K_{2,2}$ from $K_4$ leaves two disjoint edges, which cannot form a group. Hence there are three separate stars and three distinct $k$-cycles. Their star centres are different, since two stars with a common centre would require four edges at that centre. At type B the complement has degrees $3,2,2,1$, so its four edges form two separate stars, giving two distinct $k$-cycles. At type D the unique star has centre of multiplicity one, leaves of multiplicity two and an isolated fourth vertex of multiplicity three, where multiplicities refer to edges at $v$ in $G$. The two edges of multiplicity two lie on the corresponding $k$-cycle and the edge of multiplicity three is a chord.

\subsection{The two remaining counts}
\begin{proof}[Proof of Theorem~\ref{reg}]
Since $(N+1)t=\sum_v q(v)\le6n=9N$, we have $t<9$. By Lemma~\ref{three} and \eqref{mod}, $t\equiv2\pmod4$. Thus $t=2$ or $6$.

Let $p$ count the $k$-cycles. Summing Lemma~\ref{boundary} over them and \eqref{cost} over the vertices counts each boundary edge once for each cycle it leaves, at its endpoint on that cycle. We obtain
\begin{equation}\label{sandwich}
 p(N+2)\le\sum_{|C|=k}|\bd C|
 \le\frac{9N-(N+1)t}{2}.
\end{equation}

\emph{Case $t=2$.} Only types A, B and C occur. If their counts are $a,b,c$, then $b+c=N+1$ and $a=N/2-1>0$. Inequality \eqref{sandwich} gives $p\le3$. Each type A vertex forces three distinct $k$-cycles, so $p=3$ and every type A vertex lies on all three. Its three star centres each lie outside one of them and hence are not of type A. Each is joined to the vertex by an edge of multiplicity zero, excluding type C. Each type B vertex has only one such edge. Therefore
\[
 3(N/2-1)=3a\le b\le N+1,
\]
contradicting $N\ge22$.

\emph{Case $t=6$.} Now \eqref{sandwich} gives $p\le1$, excluding A and B. If D is absent, C and E cannot be adjacent because their incident multiplicities disagree. Connectivity would force $\sum_vq(v)$ to be $3N$ or $9N$, neither of which is $6(N+1)$. Thus D occurs and there is exactly one $k$-cycle $C_*$. Every edge of multiplicity two joins type D vertices, each of which has two such edges, both on $C_*$. These edges give a nonempty $2$-regular subgraph of a simple cycle and hence constitute the whole cycle. Its vertices are precisely the type D vertices. Their unique incident edges of multiplicity three are chords of $C_*$ and give a perfect matching of its vertices. This contradicts the oddness of $k=N-1$.
\end{proof}

\section{Triangles in the absence of an induced star}\label{tri}
We now drop regularity. Assume throughout the rest of the proof that $G$ has no induced $\K$. Since $G$ has no $4$-cycle, a path of two edges in $G[N_G(v)]$ is impossible. This neighbourhood consists of a matching and isolated vertices. If $\tau(v)$ counts triangles through $v$, then
\[
 \lceil d(v)/2\rceil\le \alpha(G[N_G(v)])=d(v)-\tau(v)\le3.
\]
It follows that $d(v)\in\{2,4,6\}$. Every vertex of degree four lies on a triangle. At degree six the neighbourhood is a perfect matching, so each incident edge lies on a triangle. By Lemma~\ref{local}, a cycle with two short chords has a vertex of degree $2m$. Thus
\begin{equation}\label{h}
 m\ge4\quad\Longrightarrow\quad h=0.
\end{equation}

\subsection{A common block obstruction}
We use Thomason's parity theorem \cite[Theorem~2.1]{Thom}. In a $4$-regular multigraph on at least three vertices, the number of unordered decompositions into two Hamilton cycles in which two prescribed distinct edges lie on the same cycle is even. Parallel edges are distinguished.

\begin{lemma}\label{block}
Let $A,B$ be distinct basic cycles. No set $U\subseteq V(A)\cap V(B)$ with $|U|\ge2$ is the vertex set of a consecutive arc on each cycle. The two orders on $U$ may differ.
\end{lemma}
\begin{proof}
Suppose $P\subset A$ and $Q\subset B$ are such arcs. They are edge-disjoint Hamilton paths on $U$. Any other Hamilton path in $P\cup Q$ with the ends of $P$ can replace $P$ on $A$, since the complementary arc has no internal vertex in $U$. This would give a second basic cycle containing the complementary arc. In particular the two endpoint pairs cannot coincide.

Adjoin a vertex $z$ and edges $e_1,e_2$ to the ends of $P$, and $f_1,f_2$ to the ends of $Q$, allowing parallel edges at a shared end. The resulting multigraph is $4$-regular. Closing $P,Q$ gives one Hamilton decomposition with $e_1,e_2$ together. By Thomason's theorem there is another. The other cycle of that decomposition must use $f_1,f_2$ at $z$. Deleting $z$ from the cycle using $e_1,e_2$ gives a Hamilton path with the ends of $P$. If its edge set were $E(P)$, the remaining edges would force the original decomposition. Hence we have the forbidden replacement.
\end{proof}

In particular,
\begin{equation}\label{missing}
 |V(A)\setminus V(B)|\ge2 \qquad(A\ne B).
\end{equation}
Indeed, if the difference had size one, then deleting the unique vertex outside the intersection from each cycle would give two arcs on the same $N-1$ vertices. Equality of the vertex sets is already excluded by \eqref{inter}.

\subsection{Counting the unrecorded triangles}
For a three-element subset $I$ of $\cF$, put
\[
 V_I=\{v:S(v)=I\},\qquad s_I=|V_I|.
\]
An unrecorded triangle uses three colours and each of its vertices lies on all three corresponding cycles. Since degrees are at most six, the vertices all lie in the same $V_I$. Write $u_I$ for the number of unrecorded triangles in $V_I$ and put $w_I=s_I-u_I$.

Fix $A\in I$. On vertex set $V_I$ keep just the edges of colour $A$ belonging to these unrecorded triangles. Denote the graph by $F_A(I)$. It has $u_I$ edges because each triangle contributes one edge and no edge belongs to two triangles. By \eqref{inter}, $V_I$ is a proper subset of $V(A)$. Thus $F_A(I)$ is a forest of paths, including isolated vertices, with exactly $w_I$ components. If $s_I\ge2$ and $w_I=1$, then for each $A\in I$ this forest is a single arc spanning $V_I$, contrary to Lemma~\ref{block}. We have shown
\begin{equation}\label{deficit}
 w_I\ge\min\{s_I,2\}.
\end{equation}

Let $b$ count vertices of degree four, and let $J_2,J$ count incidences of distinct recorded triangles with vertices of degrees two and four, respectively. We have $J\ge b$. The vertices of $V_I$ have $3s_I$ triangle incidences, of which precisely $3u_I$ are unrecorded. Consequently
\begin{equation}\label{starbound}
 b+3\sum_I w_I\le J_2+J+3\sum_I w_I=3T\le3R\le3(m+h).
\end{equation}
In the equality each triangle is counted at its three vertices regardless of how many cycles record it.

\begin{lemma}\label{threeagain}
Under the assumption that $G$ has no induced $\K$, we have $m=3$.
\end{lemma}
\begin{proof}
Suppose $m\ge4$. Call a pair of basic cycles covered if both lie in some $I$ with $s_I\ge2$. Let $r$ count these triples $I$, $r_1$ count triples with $s_I=1$, and $\ell$ count uncovered pairs. Then
\[
 3r+\ell\ge\binom m2,\qquad b+3r_1\ge5\ell.
\]
For the second inequality, each uncovered pair meets in at least five vertices. Each vertex in such an intersection has degree four or belongs to a singleton $V_I$. These possibilities account for at most one and at most three pairs per vertex, respectively. Using \eqref{h}, \eqref{deficit} and \eqref{starbound} yields
\[
 3m\ge b+3\sum_Iw_I\ge6r+5\ell\ge m(m-1)+3\ell.
\]
This excludes $m>4$. For $m=4$ it forces $\ell=0$ and $r=2$. But two distinct triples of a four-element set share a pair and cover only five of the six pairs.
\end{proof}

\section{Three basic cycles and the induced star}
\begin{proof}[Proof of Theorem~\ref{star}]
By Lemma~\ref{threeagain} write $\cF=\{A,B,C\}$. Put $S=V(A)\cap V(B)\cap V(C)$, $s=|S|$ and $w=w_{\cF}$. Thus $S$ consists of the vertices of degree six. Call a vertex \emph{private} if it lies on only one basic cycle, or equivalently has degree two. By \eqref{inter} and \eqref{starbound},
\begin{equation}\label{last}
 b\ge3\max\{0,5-s\},\qquad J_2+J+3w=3T\le3(3+h).
\end{equation}
Indeed, outside $S$ the three pairwise intersections are disjoint and consist of degree-four vertices.

\medskip\noindent
\emph{Case 1. No basic cycle has two short chords.}
Here $h=0$. If $s\le1$ then $b\ge12$, impossible. Thus $s\ge2$, $w\ge2$ and $b\le J\le3$.

No private vertex lies on a triangle. Otherwise its two incident edges on that triangle have the same colour, say $A$, and the third edge has another colour, say $B$. This gives a short chord on $A$ and an external triangle on $B$. Hence $T\le R-1\le2$, while $3T\ge J_2+3w\ge7$.

Every basic cycle has a private vertex. Indeed, if $A$ had none, the vertices of $V(A)\setminus V(B)$ would have label $\{A,C\}$ and those of $V(A)\setminus V(C)$ would have label $\{A,B\}$. These two disjoint sets have at least two vertices each by \eqref{missing}, contradicting $b\le3$.

On each cycle, take a maximal run of private vertices. Its two flanking vertices are distinct since $s\ge2$. Neither can have degree six, since every edge at such a vertex lies on a triangle. Thus each cycle contains at least two vertices of degree four. Counting their incidences with basic cycles gives $2b\ge6$, so $b=3$ and each cycle contains exactly two.

On $A$, one arc between its two degree-four vertices has private interior. The other contains $S$ and can contain no private vertex, as another maximal run would have to be flanked by the same two vertices. Hence $S$ itself is a consecutive block on $A$. The same holds on $B$, contradicting Lemma~\ref{block}.

\medskip\noindent
\emph{Case 2. A basic cycle $A$ has two short chords.}
Let $p,q$ be their centres. Lemma~\ref{local} gives $p,q\in S$ and these are the only exits of $A$. Each of $B,C$ has exactly one $p$--$q$ arc with interior outside $A$ and one with interior in $A$. Indeed, each run outside $A$ has flanking vertices $p,q$, and two such runs on one cycle would contradict \eqref{inter}. The inside arc has internal vertices by the same bound.

Let $u,v$ be the neighbours of $p$ on the outside arcs of $B,C$, respectively. They are distinct by edge-disjointness. The other four neighbours of $p$ lie in $A$ and none is $q$, since the centres are nonadjacent along $A$ and both inside arcs have internal vertices. None of these four is an exit of $A$, so none is adjacent to $u$ or $v$. The perfect matching in $N_G(p)$ forces $uv$ to be an edge. This gives a triangle $\Delta_p=puv$. The same argument at $q$ gives a distinct triangle $\Delta_q$.

The edge $uv$ has colour $B$ or $C$. In the first case $p,u,v$ are consecutive on $B$, with centre $u$. In the second case $p,v,u$ are consecutive on $C$, with centre $v$. Thus each of $\Delta_p,\Delta_q$ gives a short-chord centre outside $A$. They cannot give two centres on the same basic cycle, since two such centres would belong to $S$ by Lemma~\ref{local}. Nor can either cycle have any additional centre, for the same reason. Consequently $h=1$, and neither $B$ nor $C$ has an external triangle.

Suppose $uv$ has colour $B$. Then $v$ lies on both $B$ and $C$, and $u$ must lie on $C$ as well, since otherwise $\Delta_p$ would be external on the edge $pv$ of $C$. Thus $u,v$ both have degree four. Interchanging $B,C$ gives the other case. Applying this also at $q$ shows $J\ge4$, even if the two triangles share a vertex.

If $s=2$, \eqref{last} gives $b\ge9$ and \eqref{deficit} gives $w\ge2$, contradicting $J+3w\le12$. If $s\ge3$, the vertices $p,q$ are isolated in $F_A(\cF)$, since both incident edges of colour $A$ at each centre already lie in its recorded triangle. At least one other vertex remains, so $w\ge3$. We obtain the final contradiction
\[
 13\le4+3\cdot3\le J+3w\le3T\le12.\qedhere
\]
\end{proof}

\begin{corollary}
For $k\ge3$, no claw-free graph, and in particular no line graph of a simple graph, is a $\PK$-graph. If a $\PK$-graph has maximum degree at most four, then it has a vertex of degree two and a vertex of degree four on no triangle.
\end{corollary}
\begin{proof}
Deleting a leaf from an induced $\K$ gives a claw. In a line graph the neighbours of a vertex are covered by the two cliques corresponding to the ends of the original edge. For the last assertion, the centre supplied by Theorem~\ref{star} has four independent neighbours and hence lies on no triangle. By Theorem~\ref{reg} some vertex has degree less than four, and its degree is positive and even.
\end{proof}

The mixed degree case remains outside the two proofs. In particular, if $H=G-V(C)$ contains $s$ vertices of which $s_2$ have degree two in $G$, the boundary identity becomes
\[
 |\bd C|=4s-2s_2-2|E(H)|.
\]
Even if $|E(H)|\le s$ is available, the term $2s_2$ weakens the lower bound used in \eqref{sandwich}.

\section*{AI declaration}
Si Miao sponsored the use of GPT 6.3 Astra Pro. AI assistance was used to combine the two research drafts, check steps in the arguments, and prepare the English text and \LaTeX{} source. The proofs have not been formally verified.

\end{document}